\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={P-partition uniqueness for posets of height two},pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 2, 7 November 2026}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\Max}{\operatorname{Max}}

\newcommand{\suppfile}{\nolinkurl{Height_two_P_partition_uniqueness_V2_support.zip}}
\PaperTitle{P-partition uniqueness for posets of height two}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{7 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The generating series for weak order-preserving maps determines every finite poset of height at most two whose comparability graph has matching number at most three. Together with the examples of Liu and Weselcouch, this gives the exact boundary for a Greene shape of the form $(2^r,1^k)$ to guarantee uniqueness. The proof uses coefficients to count flags of ideals whose successive blocks have unique extrema. These counts recover neighborhood multiplicities for orders with at most three vertices on one side. For larger orders we compare the possible three-vertex covers using degree data, principal-ideal deletion and a two-block coefficient.
\end{abstract}
\PaperAssuranceStatus{The new reconstruction theorem and the positive shape guarantee are established by formal proofs checked in Lean. The negative direction is a published result of Liu and Weselcouch, whose construction has also been checked in Lean. The paper gives the mathematical arguments and the support identifies the exact statements and verification. An AI reader examined the exposition. No qualified human mathematical examination is documented.}
\section{Introduction}

For a finite naturally labeled poset \(P\), write
\[
K_P=\sum_{f:P\to\mathbb Z_{>0}\ {\rm weakly\ order\ preserving}}
                 \prod_{p\in P}x_{f(p)}.
\]
A natural labeling assigns increasing labels along each strict comparison, so all the constraints on \(f\) are weak. The series depends only on the underlying order. We say that \(P\) is \(K\)-unique if equality \(K_P=K_Q\) for a finite naturally labeled \(Q\) implies \(P\cong Q\) as orders.

Height counts vertices in a longest chain. Write \(\nu(P)\) for the maximum number of pairwise vertex-disjoint strict comparability edges. When the height is at most two, the nonisolated vertices are partitioned into lowers and uppers and all strict comparisons go between these sides. A matching here can have additional comparisons between its endpoints.

\begin{theorem}\label{thm:main}
Every finite poset of height at most two with \(\nu(P)\leq 3\) is \(K\)-unique.
\end{theorem}

We use the Greene shape convention in which the sum of the first \(j\) column lengths is the largest size of a union of \(j\) antichains. In particular, the first column has length equal to the width.

\begin{corollary}\label{cor:shape}
Let \(r,k\geq 0\) with \(2r+k>0\). The shape \((2^r,1^k)\) guarantees \(K\)-uniqueness for every poset of that shape if and only if \(r\leq 3\).
\end{corollary}

McNamara and Ward developed invariants of \(K_P\) and examples of equality~\cite{MW}. Liu and Weselcouch showed that \(K_P\) determines the Greene shape~\cite[Theorem~3.11 and Corollary~3.12]{LW20}, settled hooks and nearly hooks, and gave nonisomorphic examples for shapes containing \((2,2,2,2)\)~\cite{LW20}. The positive case \((2^3,1^k)\) is the remaining height-two boundary addressed here. The negative direction of Corollary~\ref{cor:shape} is their result. We give the matching-four example and its extension in Section~\ref{sec:conclusion} to make the sharpness argument explicit. Féray's cyclic inclusion--exclusion describes linear relations among quasisymmetric enumerators~\cite{Feray}. Here the question is when equality of two individual enumerators forces an isomorphism.

Sections~\ref{sec:coefficients} and~\ref{sec:small} recover the data needed for reconstruction from the coefficients. First we show that the comparison order also has height at most two, that it has the same number of isolated points, and that the isolated points can be removed. Then we reconstruct orders with at most three vertices on one side. When both sides are larger, a cover of size three meets both sides. Section~\ref{sec:mixed} compares the two possible ways to split such a cover, including the case where the relevant degrees tie.

\section{Data determined by coefficients}\label{sec:coefficients}

For a finite sequence \(s=(s_1,\dots,s_t)\) of nonnegative integers let \(C_R(s)\) count weak maps \(R\to[t]\) with fiber sizes \(s_i\). We use \([0]=\varnothing\). Such a count vanishes unless \(\sum_i s_i=|R|\). For any monomial, list the colors in its support in increasing order and compress them to an initial interval. Each weak map contributing to that monomial uses exactly those colors. Compression and expansion are inverse bijections. Thus equality of \(K\) is equivalent to equality of the positive-profile counts, including the empty profile for the constant term. Inserting or removing a zero entry leaves the count unchanged. The size of the order is the total degree of \(K_R\), which is nonzero, and reversing a profile exchanges \(R\) with its dual.

Write \(\alpha\models n\) for a composition of \(n\) into positive parts, with the empty composition allowed for \(n=0\). A weak map of profile \(\alpha\) is equivalent to a flag of ideals given by its color prefixes. If a cut has prescribed block sizes, refining the colors inside its blocks gives weak maps on the successive induced blocks. Conversely, concatenating their palettes gives a weak map of the original order. A relation from a later block to an earlier one cannot occur in this construction, by the ideal property. Consequently a sum of products of coefficient weights on the blocks is computed from the coefficients for their concatenated profiles. We will use this fact with signed weights.

\begin{lemma}\label{lem:selectors}
The coefficients determine the number of minima and maxima. They also determine the number of flags with prescribed block sizes in which each specified block has a unique minimum or a unique maximum, as prescribed for that block.
\end{lemma}

\begin{proof}
The unique-minimum functional is familiar from the theory of quasisymmetric power sums~\cite[Example~3.4]{LT}. For nonempty \(R\) of size \(n\), the following signed sum computes it directly from the coefficients.
\[
\eta(R)=\sum_{\alpha\models n}(-1)^{\ell(\alpha)-1}\alpha_{\ell(\alpha)}C_R(\alpha).
\]
The last factor marks a point \(x\) of the final block. With \(x\) fixed, the preceding nonempty proper prefixes are a strict chain of nonempty ideals avoiding \(x\). Every such ideal lies in \(R\setminus\uparrow x\). If this largest avoiding ideal is nonempty, toggle its presence at the end of the chain. The involution reverses the sign. If it is empty, the empty prefix chain contributes one and \(x\) is least. In a finite order, a unique minimum is least. Thus \(\eta\) is the indicator of a unique minimum. Reversing the profiles gives the indicator \(\bar\eta\) of a unique maximum. Use zero for both indicators on the empty order.

For fixed cut sizes, expand the product of the required indicators using these formulas. The concatenation of the block profiles computes the sum from \(C_R\). The number of minima is the number of ideals of size one. The number of maxima is the number of ideals with singleton complement. These descriptions include the singleton order, and both counts are zero for the empty order.
\end{proof}

\begin{lemma}\label{lem:delete}
For each positive size \(a\), the coefficients determine the number of principal ideals of that size. If there is exactly one such ideal, they determine the enumerator of its complement as an induced order. The dual assertions hold for principal filters.
\end{lemma}

\begin{proof}
Apply \(\bar\eta\) to an ideal of size \(a\). This gives a coefficient derivation of the principal-ideal and unique-complement data used by Liu and Weselcouch~\cite[Corollary~3.6 and Lemma~3.10]{LW20}. Such an ideal has a unique maximum exactly when it is principal. Multiplying the indicator by any specified profile count on its complement and summing over cuts gives the sum of that coefficient over all the selected ideals. For a single selected ideal this is the desired coefficient on its complement. The empty complement is covered by the empty profile. Duality gives the filter statements.
\end{proof}

\subsection{Transferring the restrictions to the comparison}

Suppose \(K_P=K_Q\), and let \(n=|P|=|Q|\). For \(n=0,1\) the order is fixed. For \(n=2\), the coefficient \(C(1,1)\) is one on a chain and two on an antichain. Assume \(n\geq3\). If the counts of minima and maxima are \(m,M\), then
\[
 C_R(1,n-2,1)=mM-i,\qquad i=|\Min R\cap\Max R|.
\]
Indeed the first singleton must be minimal, the last maximal, and any distinct pair can occupy these positions with all other vertices in the middle. The intersection consists of the isolated vertices. The condition of height at most two is equivalent to every vertex being minimal or maximal, which gives \(m+M-i=n\). Thus the height bound transfers and the numbers of isolates agree.

To transfer an antichain size, define
\[
\chi(R)=\sum_{\alpha\models |R|}(-1)^{\ell(\alpha)}C_R(\alpha).
\]
For nonempty \(R\), selecting the ideal preceding the last nonempty block gives \(\chi(R)=-\sum_{I\subsetneq R}\chi(I)\), with the sum over proper ideals. The function that takes value \((-1)^{|R|}\) on antichains and zero elsewhere satisfies the same recurrence and takes value one on the empty order. To see this, sum that function over all ideals of nonempty \(R\). Antichain ideals are precisely the subsets of its minimal elements, so the sum is zero.

Now fix three block sizes \(a,b,c\) summing to \(n\), with \(b>0\) and allowing the outer blocks to be empty. Apply \(\chi\) only to the middle block by concatenating a first block of size \(a\), a composition of \(b\), and a last block of size \(c\). This gives \((-1)^b\) times the number of pairs of nested ideals \(I\subseteq J\) with \(|I|=a\), \(|J\setminus I|=b\), \(|R\setminus J|=c\), and \(J\setminus I\) an antichain. Every nonempty antichain \(S\) can occur as such a middle block. Take \(J=\downarrow S\) and \(I=J\setminus S\). The latter is an ideal because the elements of \(S\) are maximal in \(J\). The empty antichain always exists. Thus the existence of an antichain of any given size is determined by the coefficients.

In height at most two the strict comparability graph is bipartite, with isolated points assignable to either side. The complement of an antichain is a vertex cover. The bipartite matching--cover theorem~\cite{Konig} gives an antichain of size \(n-\nu(P)\) in \(P\). The corresponding size in \(Q\) gives a vertex cover of size \(\nu(P)\), so \(\nu(Q)\leq\nu(P)\). Interchanging the orders also gives equality.

\subsection{Removing isolated points}

If \(x\) is isolated in \(R\), its choice of color gives
\[
C_R(s)=\sum_{j:s_j>0} C_{R-x}(s-e_j),
\]
where \(e_j\) is the \(j\)-th coordinate vector. For a fixed nonempty palette, apply this formula at \(s=t+e_1\). The term \(j=1\) is \(C_{R-x}(t)\), and every other term has first entry \(t_1+1\). Counts for profiles of the wrong total size are zero, in particular for \(t_1>|R|-1\). Descending induction on \(t_1\) therefore recovers every count for \(R-x\). The empty palette count is determined by the size. Repeating at corresponding isolates in \(P,Q\) preserves equality of the enumerators and the height and matching bounds. An isomorphism after removal extends by any bijection on the removed vertices.

\section{Reconstruction with a small side}\label{sec:small}
The pointed-partition interpretation of Liu and Weselcouch~\cite[Lemma~4.5]{LW21} motivates the block data. Here Lemma~\ref{lem:selectors} computes those data directly from the coefficients.

\begin{lemma}\label{lem:small}
A naturally labeled poset of height at most two with at most three minimal elements is $K$-unique. The same holds with maximal in place of minimal.
\end{lemma}
\begin{proof}
Suppose first that the minimal elements are $z_1,z_2,z_3$. Set $q=|P|-3$. Every other element is upper and has a nonempty neighborhood among these three minima; an isolated element is itself one of the minima. For any positive block sizes $(a_1,a_2,a_3)$, Lemma~\ref{lem:selectors} counts ordered blocks $(B_1,B_2,B_3)$ with ideal prefixes and a unique induced minimum in each block.

Two global minima cannot share a block, so each block contains exactly one, in some order $(z_i,z_j,z_k)$. If an upper element lies in block $B_s$, its block minimum must be a neighbor; the ideal-prefix condition puts all its other neighbors in blocks of index at most $s$. Its block is therefore forced to be that of its latest neighbor. Conversely this assignment always gives an allowed block partition. There is exactly one partition for each of the six orders, with multiplicities retained when their block sizes coincide.

Let $s_i$ count upper elements whose neighborhood is exactly $\{z_i\}$, let $b_{ij}$ count those with neighborhood $\{z_i,z_j\}$, and let $c$ count those adjacent to all three minima. Write $d_i$ for the total number adjacent to $z_i$. The block-size triple for order $(i,j,k)$ is
\begin{equation}\label{eq:alpha}
 (1+s_i,\ 1+s_j+b_{ij},\ 1+d_k).
\end{equation}
Thus $K_P$ determines, with multiplicity, the six pairs
\begin{equation}\label{eq:offdiag}
 \mathcal O=\{(s_i,d_k):i\ne k\}.
\end{equation}

Let $A(u)$ be half the number of observed pairs with first coordinate $u$, and $B(v)$ half the number with second coordinate $v$. Every $s_i$ and $d_i$ appears twice, so these are the multiplicity functions of their three-element multisets. Then
\begin{equation}\label{eq:diag}
 \mathcal D(u,v)=A(u)B(v)-\mathcal O(u,v)
\end{equation}
is exactly the multiplicity function of $\{(s_i,d_i):1\leq i\leq3\}$. Evaluate this formula on the whole Cartesian product $\operatorname{supp}A\times\operatorname{supp}B$, taking $\mathcal O(u,v)=0$ for pairs absent from $\mathcal O$. Indeed the Cartesian product counts all nine indexed pairs, and subtraction removes exactly the six unequal-index pairs. Repeated coordinates or repeated whole pairs cause no difficulty because all operations retain multiplicity.

Choose any ordering of the three recovered pairs. For complementary indices $\{i,j,k\}=\{1,2,3\}$, the upper elements avoiding $z_k$ have just the types $\{z_i\},\{z_j\},\{z_i,z_j\}$. Hence
\begin{equation}\label{eq:recover}
 b_{ij}=q-s_i-s_j-d_k,\qquad
 c=\sum_i d_i+\sum_i s_i-2q.
\end{equation}
The second identity follows by counting incidences: if $S=\sum_i s_i$ and $B=\sum_{i<j}b_{ij}$, then $q=S+B+c$ and $\sum_i d_i=S+2B+3c$. All seven neighborhood multiplicities are recovered, determining $P$ up to permutation of its minima. An isolated minimum has $(s_i,d_i)=(0,0)$, so it is included, as is $q=0$.

For $m=|\Min P|\leq2$, set $q=|P|-m$. With one minimum every upper element is adjacent to it. With two, write $b$ for the common-neighbor count. The two block-size terms are $(1+s_1,1+s_2+b)$ and $(1+s_2,1+s_1+b)$; their first coordinates recover $\{s_1,s_2\}$ and then $b=q-s_1-s_2$. The empty case is separate. The comparison has the same size, number of minima and height bound by Section~\ref{sec:coefficients}, so its reconstruction uses the same data. Duality proves the maximal-element version.
\end{proof}

\begin{example}\label{ex:inversion}
Take $q=4$, $(s_1,s_2,s_3)=(1,0,0)$, $b_{12}=b_{23}=c=1$, and $b_{13}=0$. The degrees are $(3,3,2)$ and the six block sizes are
\[
 (2,2,3),\ (2,1,4),\ (1,3,3),\ (1,2,4),\ (1,2,4),\ (1,2,4).
\]
The projection in~\eqref{eq:offdiag} gives the following multiplicities; the last column illustrates~\eqref{eq:diag}.
\begin{center}
\begin{tabular}{cccc}\hline
$(u,v)$ & $\mathcal O(u,v)$ & $A(u)B(v)$ & $\mathcal D(u,v)$\\\hline
$(1,2)$ &1&1&0\\
$(1,3)$ &1&2&1\\
$(0,2)$ &1&2&1\\
$(0,3)$ &3&4&1\\\hline
\end{tabular}
\end{center}
Order the paired data as $(1,3),(0,3),(0,2)$. Formula~\eqref{eq:recover} gives $b_{12}=1$, $b_{13}=0$, $b_{23}=1$ and $c=1$, restoring the four upper elements.

Pairs absent from $\mathcal O$ can also be recovered. With just one upper element above $z_1$, the multiset $\mathcal O$ has two copies each of $(0,1)$, $(0,0)$ and $(1,0)$. Nevertheless $\mathcal D(1,1)=1\cdot1-0=1$, recovering the minimum adjacent to that upper element.
\end{example}

\section{Mixed covers}\label{sec:mixed}

After Lemma~\ref{lem:small}, the remaining reconstruction concerns orders with at least four vertices on each side. We treat these orders after removing isolated points, so every vertex is incident with an edge.

\begin{lemma}\label{lem:mixed}
Let \(P,Q\) have height at most two, no isolated points, at least four vertices on each side, and \(\nu(P),\nu(Q)\leq 3\). If \(K_P=K_Q\), then \(P\cong Q\).
\end{lemma}

\begin{proof}
The sides are \(\Min P,\Max P\) and \(\Min Q,\Max Q\). Their sizes agree by Lemma~\ref{lem:selectors}. Write \(m\) and \(N\) for the numbers of lower and upper vertices, respectively. The bipartite matching--cover theorem gives a cover of size at most three in each order. A cover contained in one side must contain every vertex of that side, since omitting one leaves an incident edge uncovered. Thus each cover meets both sides. If a cover has one vertex on each side, add a second lower vertex to it. We can therefore use covers with splits \((2,1)\) or \((1,2)\).

First consider an order with a \((2,1)\) cover \(\{a,b,c\}\), where \(a,b\) are lower and \(c\) is upper. Each of the \(m-2\) other lower vertices is adjacent only to \(c\). Each upper vertex other than \(c\) has neighborhood \(\{a\}\), \(\{b\}\), or \(\{a,b\}\). Let \(u,v,w\) be their respective counts, and let \(e_a,e_b\in\{0,1\}\) record the edges from \(a,b\) to \(c\). Then
\begin{align}
N&=u+v+w+1,\qquad \deg(c)=m-2+e_a+e_b,\label{eq:mixed-parameters}\\
\text{upper degrees}&=\{1^{u+v},2^w,\deg(c)\},\qquad
\text{lower degrees}=\{1^{m-2},u+w+e_a,v+w+e_b\}.\notag
\end{align}
The braces denote multisets. The parameters determine the order up to interchanging \(a,b\). Indeed they specify the attachments of the \(m-2\) lower leaves and the multiplicity of every neighborhood of an upper vertex.

An upper vertex of degree \(d\) generates a principal ideal of size \(d+1\), whereas a lower vertex generates one of size one. Thus Lemma~\ref{lem:delete} gives the upper degree multiset, and its dual gives the lower one. If \(\deg(c)\geq 3\), then \(c\) is the unique upper vertex of degree at least three. In a comparison with the same unique high degree, Lemma~\ref{lem:delete} gives equal enumerators for the complements of the two selected principal ideals. We will use their numbers of minima, denoted by \(J\), and, in one case, their numbers of principal ideals of size three.

\paragraph{Equal splits.}
When both orders admit \((1,2)\) covers, dualize both. Suppose both now have \((2,1)\) covers. If the center has degree at least three in one, the upper degree multiset identifies the center of the other with the same degree. Equation~\eqref{eq:mixed-parameters} gives \(w\), \(u+v\), and \(e_a+e_b\). If both flags are zero or both are one, remove the \(m-2\) prescribed occurrences of degree one from the lower multiset, then subtract \(w+e_a\) from each remaining degree. The result is the unordered pair \(\{u,v\}\). If exactly one flag is one, name the attached core vertex \(a\). After deleting \(\downarrow c\), the only remaining lower is \(b\). The \(u\) uppers formerly adjacent only to \(a\) become isolated, while the other uppers still have \(b\) below them. Hence \(J=1+u\), which recovers \(u\), and then \(v\).

If the center has degree at most two, its degree is exactly two, \(m=4\), and both flags vanish. The upper multiset forces the same situation in the other order. There are \(w+1\) degree-two uppers because the center also contributes one. Recover \(w\) by subtracting that contribution, and use the two lower core degrees as in the zero-flag case above. This completes the equal-split reconstruction, including a center whose degree ties with that of another upper vertex.

\paragraph{Opposite splits with a high center.}
We can exchange the orders to give \(P\) the \((2,1)\) cover. If its lower side has at least five vertices, then \(\deg(c)\geq3\). If instead the upper side has at least five, dualize and exchange the orders to arrange at least five lowers in the \((2,1)\) order. The following argument applies whenever the resulting \(c\) has degree at least three, including when both side sizes are four.

Write the \((1,2)\) cover of \(Q\) as a lower \(A\) and two uppers \(C,D\). The other \(N-2\) uppers are leaves at \(A\). The upper multiset therefore identifies \(C\), after exchanging \(C,D\) if needed, as the unique upper of degree \(\deg(c)\geq3\). The other cover upper \(D\) has degree at most two. If \(D\) has at most one neighbor outside \(\{A\}\), choose \(B\ne A\) to be that neighbor if present, and otherwise choose any \(B\ne A\). Then \(\{A,B,C\}\) is a \((2,1)\) cover and the equal-split proof applies.

It remains that \(D\) has two neighbors, neither equal to \(A\). Every lower vertex other than \(A\) is adjacent to \(C\) or \(D\), since it has an incident edge and all other uppers are leaves at \(A\). We compare the number of neighbors of \(D\) that are also adjacent to \(C\).

\begin{itemize}
\item If both are shared, they and \(A\) have lower degree at least two. Thus \(Q\) has at most \(m-3\) lower leaves, while \(P\) has at least \(m-2\).

\item Suppose exactly one is shared and \(A\) is adjacent to \(C\). The neighbors of \(C\) are all lowers except the unshared neighbor of \(D\). Its degree is \(m-1\), so \(P\) has exactly one attachment flag. Deleting \(\downarrow C\) leaves one two-element chain and \(N-2\) isolated uppers, giving \(J=N-1\). In \(P\), naming the attached core vertex \(a\), equality of \(J\) gives \(u=N-2\) and hence \(v+w=1\). The unattached core vertex \(b\) is then a lower leaf, so \(P\) has at least \(m-1\) lower leaves. In \(Q\), \(A\) and the shared neighbor are both nonleaves, giving at most \(m-2\) lower leaves.

\item Suppose exactly one is shared and \(A\) is not adjacent to \(C\). The neighbors of \(C\) omit \(A\) and the unshared neighbor of \(D\), and include every other lower vertex. The matching center degree \(m-2\) makes both flags of \(P\) zero. The upper \(D\) contributes the unique degree-two entry in \(Q\), so \(w=1\) in \(P\). After deleting \(\downarrow c\), the upper of type \(\{a,b\}\) generates an ideal of size three. After deleting \(\downarrow C\), \(D\) has only the unshared neighbor and each of the other surviving uppers has only \(A\) below it. This complement has no principal ideal of size three.

\item If no neighbor is shared and \(A\) is adjacent to \(C\), the neighbors of \(C\) omit just the two neighbors of \(D\). Again both flags of \(P\) are zero. Deleting \(\downarrow C\) leaves two lower vertices below \(D\) and \(N-2\) isolated uppers, so \(J=N\). Deleting \(\downarrow c\) leaves the two core lowers, and every surviving upper has a core lower below it. Thus \(J=2\) in \(P\), which differs from \(N\geq4\).

\item If no neighbor is shared and \(A\) is not adjacent to \(C\), at least three lowers lie outside the neighborhood of \(C\). Its degree is at most \(m-3\), whereas \(\deg(c)\geq m-2\).
\end{itemize}

Each case contradicts equality of the degree multisets or of the indicated selected-complement data.

\paragraph{The four-by-four tie.}
Only the opposite-split case with \(m=N=4\) and \(\deg(c)=2\) remains. Both flags in \(P\) vanish. Every upper degree in \(Q\) is at most two. Try each cover upper in the role of \(D\) in the preceding reduction to a \((2,1)\) cover. If neither works, \(C,D\) both have degree two and neither is adjacent to \(A\). Thus \(A\) has degree two from the two outside uppers.

In \(Q^{\mathrm{op}}\) the \((2,1)\) cover has lower core \(C,D\) and upper center \(A\). Both core degrees are two and both flags are zero. The three other uppers then have multiplicities \(u,v,w\) satisfying
\[
u+w=v+w=2,\qquad u+v+w=3,
\]
so \(u=v=w=1\). The upper histogram of \(Q^{\mathrm{op}}\) has two degree-two vertices, the center and the upper of double type. Thus the lower histogram of \(Q\), and hence that of \(P\), also has two degree-two vertices. The noncore lowers of \(P\) are leaves, so both core degrees of \(P\) are two. The same equations give \(u=v=w=1\) in \(P\). Therefore \(P\) and \(Q^{\mathrm{op}}\) both have the same normal form \(T\).

The two lower leaves with their center contribute \(1+2z+z^2+z^3\) to the ideal-size polynomial of \(T\). For the component on the two core lowers and the three other uppers, choose no core lower, exactly one, or both. The respective terms are \(1\), \(2z(1+z)\), and \(z^2(1+z)^3\). Consequently the polynomial for all ideals of \(T\) is
\[
(1+2z+z^2+z^3)\bigl(1+2z(1+z)+z^2(1+z)^3\bigr).
\]
Its coefficients at \(z^3,z^5\) are \(12,13\). An ideal of size three in \(T^{\mathrm{op}}\) is the complement of an ideal of size five in \(T\). The coefficient of \(x_1^3x_2^5\) counts size-three ideals, so it distinguishes \(T\) and \(T^{\mathrm{op}}\). This contradicts \(K_P=K_Q\) and exhausts the opposite splits.
\end{proof}

\section{Classification and sharpness}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The argument in Section~\ref{sec:coefficients} settles orders on at most two points. For larger orders it transfers the height and matching bounds to \(Q\) and gives equal numbers of isolates. Remove the isolates from both orders, retaining equality of their enumerators. If either side has at most three vertices, Lemma~\ref{lem:small} gives the isomorphism. Otherwise Lemma~\ref{lem:mixed} applies. Reattach the same number of isolates to extend the isomorphism to the original orders.
\end{proof}

For Greene shape \((2^r,1^k)\), the size is \(2r+k\), the width is \(r+k\), and the entire order is a union of two antichains. Conversely a poset of height at most two is covered by two antichains, and its shape has no row longer than two. Its width is the size minus the matching number by the bipartite matching--cover theorem. Thus the shape in this case is \((2^\nu,1^{n-2\nu})\). In particular \(r\leq3\) gives the hypotheses of Theorem~\ref{thm:main}.

For the converse use the pair in Liu and Weselcouch~\cite[Example~5.4, p.~24]{LW20}. Start with the order \(R\) with lower vertices \(1,2,3,4\) and upper vertices \(5,6,7,8\), whose lower neighborhoods at the four upper vertices are, in order,
\[
 \{1,2\},\quad \{2,3\},\quad \{3,4\},\quad \{1,4\}.
\]
Add \(1<6\) and \(3<5\) to obtain \(P_0\). Add \(2<7\) and \(3<5\) to obtain \(Q_0\). Rotating both lists of labels sends \(R\) with \(1<6\) to \(R\) with \(2<7\), so these singly augmented orders have equal counts on each profile. A map of \(R\) violating \(f(3)\leq f(5)\) satisfies
\[
 f(1)\leq f(5)< f(3)\leq f(6),\qquad
 f(2)\leq f(5)< f(3)\leq f(7).
\]
Such a map satisfies both alternative added inequalities. The same set of maps is therefore removed from the two singly augmented orders by requiring \(3<5\), profile by profile. It follows that \(K_{P_0}=K_{Q_0}\).

The vertices \(5,6\) of \(P_0\) have the same nonempty set of strict predecessors. The four nonempty predecessor sets in \(Q_0\) are \(\{1,2,3\}\), \(\{2,3\}\), \(\{2,3,4\}\), and \(\{1,4\}\), all distinct. Thus \(P_0\) and \(Q_0\) are nonisomorphic. The edges \((1,5),(2,6),(3,7),(4,8)\) give a matching of size four in both. The four lowers form a cover of that size. Both orders have width four and shape \((2^4)\).

\begin{proof}[Completion of the proof of Corollary~\ref{cor:shape}]
For \(r\geq4\) adjoin to each seed \(r-4\) disjoint two-element chains and \(k\) isolated points. Call this common disjoint summand \(D\). If \(P\sqcup D\) is a disjoint union, restriction and gluing of maps give
\[
 C_{P\sqcup D}(s)=
     \sum_{0\leq t\leq s} C_P(t)C_D(s-t),
\]
with coordinatewise bounds. Thus the two enlarged orders have equal series. Width adds over disjoint summands, since unions of maximum antichains attain the sum, and restriction bounds every antichain by that sum. Here the size is \(2r+k\), the width is \(r+k\), and the height is at most two. Hence the shape is \((2^r,1^k)\).

The repetition of a nonempty predecessor set in \(P_0\) persists. In the enlarged \(Q_0\), the tops of the chains have distinct singleton predecessor sets, and any nonempty sets from different summands are disjoint. Thus all nonempty predecessor sets in the enlarged \(Q_0\) remain distinct. The enlarged orders are nonisomorphic. This gives the negative direction for every \(r\geq4\) and \(k\geq0\), as in Liu and Weselcouch~\cite[Theorem~5.5]{LW20}.
\end{proof}

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\noindent\textbf{Scope and further directions.} We use natural labelings and weak maps. In the reconstruction theorem the source has height at most two and matching number at most three, with isolates allowed. The comparison may be any finite naturally labeled poset. The shape result concerns a uniform guarantee of uniqueness. Individual equivalence classes at larger matching numbers and shapes of greater height are separate questions.

\noindent\textbf{Research standard, status and verification.} The author follows his published \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), v2.6 Accepted, adopted 22 October 2026~\cite{AIMR}. Theorem~\ref{thm:main} and the positive direction of Corollary~\ref{cor:shape} are mechanically established. Liu and Weselcouch's negative direction has a checked construction~\cite{LW20}. The formal series uses the integer counts embedded in the rationals. The report maps the proofs to the Lean declarations.

\noindent\textbf{AI assistance and actual human assessment.} Codex and ChatGPT assisted with proofs, formalization, computation, literature comparison, criticism and writing. Claude supplied the initial packet and reviewed Revision~1 and the revised proof route and assurance of the proposed Version~2. The exact Revision~1 article bytes examined are unconfirmed. The support records the review scope and dispositions. Fresh Codex contexts reviewed the exposition separately from drafting. The author set the scope and commissioned the checks. No qualified human mathematical examination is documented.

\noindent\textbf{Tools and computational resources.} At the author's direction, Codex ran Lean 4.35.0 with pinned mathlib and replayed the proof closure with the same reference kernel and recorded axioms. Python uses exact integers for the bounded finite controls. The replay uses pinned compiled upstream libraries and runs locally under a resource guard.

\noindent\textbf{Reproducibility and supporting material.} The Version~2 support record is at
\par\nobreak\noindent\mbox{\url{https://doi.org/10.5281/zenodo.24043008}}.
\par\nobreak\noindent\mbox{\suppfile}
\par\noindent Start with \texttt{README.md}. The guide \texttt{REPRODUCE.md} distinguishes file checks, finite controls and the full proof replay. The \emph{Verification and reproducibility report} is at
\par\nobreak\noindent\mbox{\nolinkurl{report/Verification_and_reproducibility_report_V2.pdf}}.

\noindent\textbf{Reuse and corrections.} Original text, code and data are offered under CC0~1.0, subject to third-party rights and notices. Robert Barritz is responsible for corrections and version preservation. Report possible corrections through \url{https://tally.so/r/XxVr7O}, identifying the edition and statement. Material corrections will be recorded in a successor that preserves the earlier edition.

\end{document}